\documentclass[11pt]{amsart}

\usepackage{amssymb,verbatim}
\usepackage{amsmath,amsfonts}
\usepackage[mathscr]{euscript} 
\usepackage{amsthm}
\usepackage{url}
\usepackage{graphicx} 
\usepackage{enumitem} 
\usepackage{lmodern,tikz,booktabs}
\usepackage{hyperref}

\hypersetup{colorlinks} 
\IfFileExists{bbm.sty}{\usepackage{bbm}}{}
\usepackage{bm} 
\usepackage{mathrsfs} 
\usepackage{cancel} 

\IfFileExists{todonotes.sty}{\usepackage[colorinlistoftodos]{todonotes}}{}

\RequirePackage{cleveref}
\usepackage{hypcap}
\hypersetup{colorlinks=true, citecolor=darkblue, linkcolor=darkblue}
\definecolor{darkblue}{rgb}{0.0,0,0.7}
\newcommand{\darkblue}{\color{darkblue}}

\definecolor{darkred}{rgb}{0.68,0,0}

\definecolor{darkgreen}{rgb}{0,.28,0}

\definecolor{magenta}{rgb}{.36, 0, .36}

\newcommand{\defn}[1]{\emph{\darkblue #1}}

\setlist[enumerate]{
	label=\textnormal{({\roman*})},
	ref={\roman*}}

\makeatletter
\def\th@plain{%
	\thm@notefont{}
	\itshape 
}
\def\th@definition{%
	\thm@notefont{}
	\normalfont 
}
\makeatother

\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}

\newtheorem*{claim*}{Claim}

\newtheorem{prop}[thm]{Proposition}

\newtheorem{conv}[thm]{Convention}

\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}

\numberwithin{figure}{section}
\numberwithin{equation}{section}

\def\zz{\mathbb Z}

\def\sm{\smallsetminus}

\def\Ga{\Gamma}

\def\cS{\mathcal S}
\def\cT{\mathcal T}

\def\<{\langle}
\def\>{\rangle}

\def\0{{\mathbf 0}}

\def\nothing{\varnothing}

\def\.{\hskip.06cm}
\def\ts{\hskip.03cm}

\def\.{\hskip.06cm}
\def\ts{\hskip.03cm}

\newcommand{\textsu}[1]{\textup{\textsf{#1}}}

\newcommand{\ComCla}[1]{\textup{\textsu{#1}}}

\newcommand{\sharpP}{\ComCla{\#P}}

\newcommand{\NP}{\ComCla{NP}}

\renewcommand{\P}{\ComCla{P}}

\definecolor{sea}{RGB}{0,102,115}
\definecolor{rust}{RGB}{161,64,21}
\title[Tiling simply connected regions with L-trominos]
{Tiling simply connected regions with L-trominos}
\date{December 28, 2026}
\author[\ts Igor Pak]{Igor Pak}
\address[Igor Pak]{Department of Mathematics, UCLA,  Los Angeles, CA 90095.}
\email{\texttt{pak@math.ucla.edu}}

\begin{document}

\begin{abstract}
We give a linear time algorithm for tiling a simply connected region
of the square lattice by the four rotations of the $L$-tromino.
This answers a question of Moore and Robson (2001).  We reduce
tileability to covering certain cells near the boundary and checking
area congruences modulo three.  The proof uses an exhaustive
calculation on an $8\times 8$ square.  Given only the boundary, we
can decide tileability in time linear in the perimeter.
\end{abstract}

\maketitle
\vskip-1.5cm

\section{Introduction}\label{s:intro}

\subsection{L-trominos}\label{ss:two}
Identify the unit squares of the square lattice, called \defn{cells},
with their centers in \ts $\zz^2$.  Two cells are \defn{adjacent}
\ts if they share a side.  A \defn{region} \ts $\Ga$ \ts is a finite
nonempty connected set of cells.  It is \defn{simply connected}
\ts if \ts $\zz^2\sm\Ga$ \ts is also connected.

Up to translations and rotations, there are two regions of area three.
The \defn{straight tromino} \ts is a \ts $1\times 3$ \ts rectangle.
The \defn{\mbox{$L$-tromino}} \ts consists of three cells of a
\ts $2\times 2$ \ts square.  A \defn{tiling} \ts of a region by a
given tile is a partition into translated and rotated copies of the tile.

For general regions, tileability is \ts $\NP$-complete for both
the straight tromino \cite{BNRR95} and the $L$-tromino \cite{MR01}.
For simply connected regions, Kenyon and Kenyon \cite{KK92} gave a
linear time algorithm for the straight tromino.  Moore and Robson
\cite[\S5, Question~2]{MR01} asked whether tileability by the
$L$-tromino is in \ts $\P$ \ts for simply connected regions
(see also \cite[\S7.3]{Pak03}).

\smallskip
\begin{thm}\label{thm:main}
Let \ts $\Ga$ \ts be a simply connected region of area \ts $n$.
In time \ts $O(n)$ \ts one can construct a tiling of \ts $\Ga$
\ts by $L$-trominos, or decide that no such tiling exists.
\end{thm}
\smallskip

Here the input is a list of the \ts $n$ \ts cells, given by their
coordinate, and we assume that both coordinates lie between \ts 
$0$ \ts and \ts $n-1$.  Preliminary calculations show that the 
constant implied by the $O(n)$ notation is on the order of $10^{36}$; 
we neither compute it nor try to optimize it. 

Akagi et~al.~\cite[\S6]{AGMSV20} asked the same question
for \defn{orthogonally convex} \ts regions, in which each nonempty
row and column is an interval.  Recently, Hughes
\cite[Thm.~1]{Hug26a} gave a polynomial time algorithm for this
case.  The row condition alone implies simple connectivity, since
every missing cell has a horizontal ray to infinity avoiding the region.

\smallskip
\subsection{Outline of the proof}\label{ss:idea}
Suppose the uncovered areas of two neighboring squares are congruent
to \ts $1$ \ts and \ts $2$ \ts modulo three.  One $L$-tromino
across their common side can correct both remainders.  Can we do
this along several sides and still tile what remains?

In \ts $\S$\ref{s:boundary} \ts we divide the interior into
\ts $8\times 8$ \ts squares grouped in blocks of four.  This leaves
at most two sides of each square exposed.  A calculation on one
square allows us to balance the areas along a spanning tree of
squares.  Thus it suffices to cover certain cells near the boundary
and check one congruence per component of the interior.

In \ts $\S$\ref{s:algorithm} \ts we use simple connectivity to find
such a covering.  All cells for which we need to choose tiles lie
within bounded distance of the outer face of the grid graph.
This allows us to check the local choices and the congruences by
dynamic programming on a tree.  In \ts $\S$\ref{ss:perimeter} \ts
we give a faster algorithm when the input is the boundary.
In \ts $\S$\ref{ss:second} \ts we give a second proof of
Theorem~\ref{thm:main} using a lemma of Hughes.  We sketch the
extension to regions with holes in \ts $\S$\ref{s:holes}.

\section{Background}\label{s:history}

\subsection{Deficient boards}\label{ss:boards}
Famously, Golomb \cite{Gol54} showed that a \ts $2^k\times 2^k$ \ts board
with any one cell removed can be tiled by $L$-trominos.  Indeed,
divide the board into four equal squares.  Cover the three central
cells belonging to the three intact squares by one tile.  Each
square now has one cell missing, and induction from \ts $k=1$ \ts finishes the proof.

Similarly, Chu and Johnsonbaugh \cite{CJ86} studied the same problem for a
square of arbitrary side length.  Except for side length~$5$, divisibility
of the remaining area by three suffices.  On a \ts $5\times 5$
\ts board one can remove a corner and tile the rest.  Removing a
neighbor of the corner instead leaves all nine cells in odd rows
and odd columns, and each of the eight tiles covers at most one.

More recently, Ash and Golomb \cite{AG04}
classified the rectangles with one cell removed.
Aanjaneya \cite{Aan09} treated rectangles with a domino removed.
See also Akagi et~al.~\cite{AGMSV20} on Aztec diamonds and Aztec
rectangles, and Meyrath \cite{Mey25} on staircases with one cell
removed.  Hughes \cite{Hug26b} recently characterized the tileable
Young diagrams in terms of their row lengths.

In Lemma~\ref{lem:square} the missing cells of a square come from
tiles crossing its sides.  There can be many such cells, and their
positions matter.

\smallskip
\subsection{The role of simple connectivity}\label{ss:history}
Consider a horizontal bar of length \ts $a$ \ts and a vertical bar of
length \ts $b$, where \ts $a,b\ge 2$ \ts are fixed.  The hardness result
of \cite{BNRR95} and the algorithm of \cite{KK92} apply whenever
\ts $\max(a,b)\ge 3$.  For simply connected regions, R\'emila
\cite{Rem05} gave a quadratic time algorithm for translates of
any two fixed rectangles.

Pak and Yang \cite{PY13} proved that a fixed finite set of rectangles
suffices for \ts $\NP$-completeness even on simply connected regions.
The bound of \ts $10^6$ \ts rectangles in \cite{PY13} was reduced to
\ts $117$ \ts by Jed Yang \cite[Thm.~3.3.2]{Yan13} and to \ts $111$
\ts by Chao Yang and Zhang \cite[Thm.~4]{YZ24}.  Recently, Chao Yang
and Shen \cite{YS26} showed that translates of the \ts $26\times 1$,
\ts $30\times 1$ \ts and \ts $7\times 2$ \ts rectangles suffice
even when every nonempty row is an interval.

For general regions, Akagi et~al.~\cite[\S4]{AGMSV20} proved that
tileability by $L$-trominos remains \ts $\NP$-complete when only two
opposite rotations are allowed.  For a simply connected region tiled
by this pair, the difference between the numbers of tiles of the two
orientations depends only on the region.  This is the ribbon version
of the Conway--Lagarias invariant \cite{CL90,Pak00}.  The difference
remains invariant even if one also allows straight trominos in both
orientations.

With all four rotations, the tile counts satisfy congruences
modulo three \cite[Thm.~10.3]{Pak00}.  For example, each tile
contributes \ts $\pm1$ \ts to the sum of horizontal coordinates
modulo three, according to its orientation.

Horiyama et~al.~\cite{HINSU17} proved that counting tilings of
general regions by all four rotations of the $L$-tromino is
\ts $\sharpP$-complete.  When the cells at the bends of all tiles
are prescribed, Akagi, Canale and Villagra \cite{ACV21} count tilings
in linear time.  Our algorithm does not count tilings, since many
tilings can give the same covering near the boundary.

\smallskip
\subsection{Removing the interior}\label{ss:prior}
Thurston's algorithm \cite{Thu90} for tiling simply connected regions
by dominos removes one domino at a time from the boundary.  If a tiling
exists, a vertex of maximum boundary height determines a domino
in the minimum height tiling.  After removing this domino, one
proceeds recursively on the remaining components.

Aamand et~al.~\cite{AARA23} remove part of the interior in their
algorithm for maximum domino packings.  They work with binary
coordinates and use a boundary strip whose width depends on the
number of corners.  Here a constant width suffices.

For $L$-trominos, Akagi et~al.~\cite[\S5]{AGMSV20} showed that if
each cell of a region is replaced by a \ts $2\times2$ \ts square,
divisibility of the area by three suffices.  Our interior is a union
of larger squares.  The difficulty is that some cells of these
squares are already covered by tiles crossing their sides.

Pak, Sheffer and Tassy \cite[Thms.~1.2 and~1.3]{PST16} gave a
domino tileability algorithm for simply connected regions which
runs in nearly linear time in the \emph{perimeter}.  Given the
boundary of length \ts $p$, they decide tileability in time
\ts $O(p\log p)$.  With the same preprocessing time, they can
report the domino covering any given cell in a fixed tiling in
time \ts $O(\log^2 p)$.

\emph{Can one speed up Theorem~\ref{thm:main} in the same way?}
Listing all tiles can take \ts $\Omega(p^2)$ \ts time, even for
a square.  We answer the question for both decision and individual
cell queries in \ts $\S$\ref{ss:perimeter}.

\section{Covering the boundary}\label{s:boundary}

\subsection{The marked cells}\label{ss:marked}
Let \ts $\Ga$ \ts be arbitrary.  From now on a \defn{tile} \ts
is an $L$-tromino in any of the four orientations.

Partition \ts $\zz^2$ \ts into translates of \ts $\{0,\ldots,15\}^2$
\ts by \ts $16\zz^2$.  Let \ts $F$ \ts be the union of the
\defn{full blocks}, those contained in \ts $\Ga$.  Divide each
full block into four \ts $8\times 8$ \ts squares.  A side of a square
is \defn{exposed} \ts if there is no square of \ts $F$ \ts across it.
Only the two sides on the outside of its block can be exposed.

Our first task is to cover \ts $\Ga\sm F$.  A tile doing so
may use cells of \ts $F$.  To control what remains, we require
a few more cells to be covered at the same time.

We mark the following cells of \ts $\Ga$.
\begin{enumerate}[itemsep=2pt,topsep=4pt,beginpenalty=10000,midpenalty=10000]
\item All cells of \ts $\Ga\sm F$.
\item All cells of \ts $F$ \ts sharing a side or a corner with a cell outside \ts $F$.
\item In each square with two exposed sides, the cell in the second
row and second column counting from these sides.
\end{enumerate}
We explain the need for~(iii) in \ts $\S$\ref{ss:corner}.

A \defn{packing} \ts in a set of cells is a collection of pairwise
disjoint tiles contained in that set.  Write \ts $V(\cT)$ \ts for the cells covered
by a packing \ts $\cT$.  Call a tile in \ts $\Ga$ \ts a
\defn{candidate} \ts if it covers at least one marked cell.

\smallskip
\begin{prop}\label{prop:boundary}
A region \ts $\Ga$ \ts is tileable if and only if some packing
\ts $\cT$ \ts of candidates covers all marked cells and satisfies
\begin{equation}\label{eq:cong}
\bigl|C\sm V(\cT)\bigr| \ \equiv\ 0\pmod 3
\qquad\text{for every connected component \ts $C$ \ts of \ts $F$.}
\end{equation}
\end{prop}
\smallskip

For necessity, retain just the candidates of a tiling.  Every omitted
tile lies in a single component of \ts $F$, giving~\eqref{eq:cong}.
For the converse we may change the packing inside \ts $F$.
The next lemma allows us to retile each square after balancing the areas.

\smallskip
\subsection{One square}\label{ss:square}
Let \ts $Q$ \ts be one of the \ts $8\times 8$ \ts squares.
We delete cells already covered by tiles crossing its boundary
and reserve other cells for tiles we will place later.

By symmetry take \ts $Q=\{0,\ldots,7\}^2$ \ts to be the upper left
quarter of the block \ts $\{0,\ldots,15\}^2$, with coordinates
increasing to the right and down.  Let \ts $A$ \ts be the top row,
\ts $B$ \ts the left column and \ts $e$ \ts the number of exposed
sides.  If \ts $e=1$, take \ts $A$ \ts to be exposed, reflecting
across the diagonal if necessary.

Let \ts $R_e$ \ts be the set of required cells and \ts $D_e$ \ts the
set of possible deletions (Figure~\ref{fig:local}).
\[
\begin{array}{c@{\qquad}l@{\qquad}l}
\toprule
e & R_e & D_e\\
\midrule
0 & \{(0,0)\} & \{(0,0),(1,0),(0,1)\}\\
1 & A & A\cup\{(0,1),(7,1)\}\\
2 & A\cup B\cup\{(1,1)\} & A\cup B\cup\{(7,1),(1,7)\}\\
\bottomrule
\end{array}
\]
On each unexposed side independently reserve either no cells, the cell at position
\ts $3$, or both cells at positions \ts $3,4$.  Positions are the
local coordinates along that side, starting at zero.  Let \ts $P$
\ts be the union of the reservations.  Observe that \ts $P\cap D_e=\nothing$.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.35cm,y=-.35cm]
\foreach \e/\offset in {0/0,1/12,2/24}{
\begin{scope}[shift={(\offset,0)}]
\ifnum\e=0
 \fill[sea!19] (0,0) rectangle (2,1) (0,1) rectangle (1,2);
\fi
\ifnum\e=1
 \fill[sea!19] (0,0) rectangle (8,1) (0,1) rectangle (1,2) (7,1) rectangle (8,2);
\fi
\ifnum\e=2
 \fill[sea!19] (0,0) rectangle (8,1) (0,1) rectangle (1,8)
                       (7,1) rectangle (8,2) (1,7) rectangle (2,8);
\fi
\foreach \i in {1,...,7}{
 \draw[black!45,line width=.26pt] (0,\i) -- (8,\i) (\i,0) -- (\i,8);
}
\draw[line width=.6pt] (0,0) rectangle (8,8);
\fill[sea] (.5,.5) circle[radius=1.7pt];
\ifnum\e>0
 \foreach \i in {1,...,7} \fill[sea] (\i+.5,.5) circle[radius=1.7pt];
\fi
\ifnum\e=2
 \foreach \i in {1,...,7} \fill[sea] (.5,\i+.5) circle[radius=1.7pt];
 \fill[sea] (1.5,1.5) circle[radius=1.7pt];
\fi
\draw[rust,line width=1pt] (7.13,3.13) rectangle (7.87,4.87)
                            (3.13,7.13) rectangle (4.87,7.87);
\ifnum\e<2
 \draw[rust,line width=1pt] (.13,3.13) rectangle (.87,4.87);
\fi
\ifnum\e=0
 \draw[rust,line width=1pt] (3.13,.13) rectangle (4.87,.87);
\fi
\node at (4,9) {\small $e=\e$};
\end{scope}}
\end{tikzpicture}
\caption{Dots mark \ts $R_e$, shading marks \ts $D_e$, and the outlines
indicate the two central cells of each unexposed side.}\label{fig:local}
\end{figure}

\smallskip
\begin{lemma}\label{lem:square}
Let \ts $H\subseteq D_e$.  Suppose a packing in \ts $Q\sm H$
\ts covers \ts $R_e\sm H$.  Then for every choice of \ts $P$,
\[
\bigl|Q\sm(H\cup P)\bigr| \,\equiv\, 0 \pmod 3
\quad\Longrightarrow\quad
Q\sm(H\cup P) \ \text{is tileable.}
\]
\end{lemma}
\smallskip

\begin{proof}
For \ts $Y\subseteq X\subseteq Q$, let \ts $f(X,Y)$ \ts be one
if some packing in \ts $X$ \ts covers \ts $Y$, and zero otherwise.
Clearly, \ts $f(X,\nothing)=1$.  For nonempty \ts $Y$, take its
first cell \ts $u$ \ts in row order.  Considering the tile covering
\ts $u$ \ts gives
\begin{equation}\label{eq:test}
f(X,Y) \ =\ \bigvee_{T\subseteq X,\,u\in T}
    f\bigl(X\sm T,\,Y\sm T\bigr),
\end{equation}
where \ts $T$ \ts runs over tiles.  There are \ts $4\cdot 7^2=196$
\ts tiles in \ts $Q$, at most twelve through any one cell.

For each subset \ts $H\subseteq D_e$, let \ts $X=Q\sm H$.
Retain \ts $H$ \ts when \ts $f(X,X\cap R_e)=1$.  For each retained
\ts $H$ \ts and each reservation \ts $P$ \ts leaving area divisible
by three, test \ts $f(X\sm P,X\sm P)=1$.
There are \ts $3^{3-e}$ \ts tests per retained \ts $H$, since
divisibility determines the number of cells reserved on the last side.
The exhaustive calculation using~\eqref{eq:test} gives
\[
\begin{array}{c@{\qquad}r@{\qquad}r@{\qquad}r@{\qquad}r}
\toprule
e & \text{all }H & \text{retained }H & \text{pairs }(H,P)&\text{failures}\\
\midrule
0&8&7&189&0\\
1&1{,}024&780&7{,}020&0\\
2&131{,}072&86{,}788&260{,}364&0\\
\bottomrule
\end{array}
\]
We verified all \ts $267{,}573$ \ts tests independently by rows.
Each tile spans two consecutive rows.  For each possible set of
cells covered from above, try all packings between the current
and next rows which avoid those cells, lie in \ts $X$ \ts and cover
the remaining cells of \ts $Y$ \ts in the current row.  Record the
set covered in the next row.  The test succeeds if the empty set
leads back to the empty set after eight steps.
\end{proof}

\smallskip
\subsection{The corner cell}\label{ss:corner}
Take \ts $e=2$ \ts and delete
all cells of \ts $A\cup B$ \ts except those in positions \ts $3,5,7$
\ts on each side.  Let \ts $H$ \ts consist of the deleted cells.
The tile covering position \ts $7$ \ts in
\ts $A$ \ts must use positions \ts $6,7$ \ts in the next row.
In turn, positions \ts $5$ \ts and \ts $3$ \ts force the pairs
\ts $4,5$ \ts and \ts $2,3$.  The same argument applies to \ts $B$.
The six forced tiles cover both exposed sides but isolate \ts $(1,1)$.
Reserving one cell on the right gives \ts $|Q\sm(H\cup P)|=54$.
Thus the lemma would be false without the extra mark.

\smallskip
\subsection{Proof of Proposition~\ref{prop:boundary}}\label{ss:proof}
Let \ts $\cT$ \ts be a packing as in the proposition.
Discard the tiles contained in individual \ts $8\times 8$ \ts squares.  The remaining packing \ts $\cS$ \ts still covers
\ts $\Ga\sm F$.  Each discarded tile frees three cells of one
component, so~\eqref{eq:cong} still holds.
We check the two hypotheses of Lemma~\ref{lem:square} for each square
\ts $Q$, with \ts $H=Q\cap V(\cS)$.

\smallskip
\noindent\emph{The deleted cells.}
Each tile of \ts $\cS$ \ts meeting \ts $Q$ \ts crosses its
boundary, so \ts $H$ \ts lies on the perimeter of \ts $Q$.
A tile covering a mark of type~(iii) lies entirely inside its square
and was discarded.  Thus each tile of \ts $\cS$ \ts covers a mark
of type~(i) or~(ii), and all its cells are within distance two
of \ts $\zz^2\sm F$ \ts in the maximum norm.

Within distance two of \ts $Q$, only the blocks above, to the
left and diagonally above to the left can be nonfull.  Thus cells
of \ts $H$ \ts satisfy \ts $y\le 1$ \ts or \ts $x\le 1$.
For \ts $e=1$ \ts the left block is full, so \ts $y\le 1$.
For \ts $e=0$ \ts both side neighbors are full, so both inequalities
hold.  On the perimeter this gives \ts $H\subseteq D_e$.

\smallskip
\noindent\emph{The required cells.}
The discarded tiles in \ts $Q$ \ts cover every marked cell of
\ts $Q\sm H$.  All cells of \ts $R_e$ \ts are marked, with one
possible exception.  If \ts $e=0$ \ts and the diagonal block is also
full, the corner \ts $(0,0)$ \ts is unmarked.  In this case
\ts $H=\nothing$ \ts by the preceding argument, and a single tile
in \ts $Q$ \ts covers \ts $R_0$.

\smallskip
\noindent\emph{Balancing the areas.}
In each component \ts $C$ \ts of \ts $F$, take a rooted spanning
tree of the squares, adjacent by a common side.  Process all nonroot
squares from the leaves up.  Let \ts $r\in\{0,1,2\}$ \ts be the
residue of the uncovered area of the current square modulo three,
after accounting for tiles placed by its children.
If \ts $r=0$, do nothing.  Otherwise reserve \ts $r$ \ts cells
in the current square and \ts $3-r$ \ts in the parent, all along
their common side.  The three cells form a tile.  Indeed, even
if the coordinates run in opposite directions, the singleton faces
one of the two central cells.  These cells are free since \ts $P\cap D_e=\nothing$ \ts
and reservations on different sides are disjoint.  Place this tile.

Now every nonroot square has uncovered area divisible by three.
So does the root, by~\eqref{eq:cong}, since each added tile covers
three cells in \ts $C$.  Lemma~\ref{lem:square} completes the tiling
in all squares independently.  \hfill$\square$

\smallskip
\begin{ex}\label{ex:block}
Figure~\ref{fig:example} shows a full block with two cells attached
at the upper left.  Keep just the shaded tile, forced by the uppermost cell.
Start at the lower left square and proceed counterclockwise.
The first square has \ts $64$ \ts cells free, so take one cell there
and two in the next square.  This leaves \ts $62$ \ts cells in the
second square, so take two there and one in the third.  Both upper
squares now have \ts $63$ \ts cells free.
\end{ex}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.225cm,y=-.225cm,line join=round]
\begin{scope}[shift={(0,0)}]
\fill[sea!38] (-1,-1) -- (0,-1) -- (0,0) -- (1,0) -- (1,1) -- (-1,1) -- cycle;
\foreach \j in {1,...,15}{
\draw[black!22,line width=.16pt] (0,\j) -- (16,\j) (\j,0) -- (\j,16);
}
\draw[black!22,line width=.16pt] (-1,0) -- (0,0) (0,0) -- (0,1);
\draw[line width=.55pt] (-1,-1) -- (0,-1) -- (0,0) -- (16,0) -- (16,16)
  -- (0,16) -- (0,1) -- (-1,1) -- cycle;
\foreach \j in {0,...,15}{
\fill[darkblue] (\j+.5,.5) circle[radius=1.02pt] (\j+.5,15.5) circle[radius=1.02pt]
 (.5,\j+.5) circle[radius=1.02pt] (15.5,\j+.5) circle[radius=1.02pt];
}
\foreach \a/\b in {1/1,1/14,14/1,14/14,-1/-1,-1/0}
 \fill[darkblue] (\a+.5,\b+.5) circle[radius=1.02pt];
\draw[black!75,line width=.65pt] (8,0) -- (8,16) (0,8) -- (16,8);
\draw[sea,line width=.72pt] (-1,-1) -- (0,-1) -- (0,0) -- (1,0) -- (1,1) -- (-1,1) -- cycle;
\end{scope}
\begin{scope}[shift={(22,0)}]
\fill[sea!38] (-1,-1) -- (0,-1) -- (0,0) -- (1,0) -- (1,1) -- (-1,1) -- cycle;
\fill[rust!48] (7,12) -- (8,12) -- (8,11) -- (9,11) -- (9,13) -- (7,13) -- cycle;
\fill[rust!48] (11,8) -- (12,8) -- (12,7) -- (13,7) -- (13,9) -- (11,9) -- cycle;
\foreach \j in {1,...,15}{
\draw[black!22,line width=.16pt] (0,\j) -- (16,\j) (\j,0) -- (\j,16);
}
\draw[black!22,line width=.16pt] (-1,0) -- (0,0) (0,0) -- (0,1);
\draw[line width=.55pt] (-1,-1) -- (0,-1) -- (0,0) -- (16,0) -- (16,16)
  -- (0,16) -- (0,1) -- (-1,1) -- cycle;
\node[fill=white,inner sep=1.4pt] at (4,4) {\small $63$};
\node[fill=white,inner sep=1.4pt] at (12,4) {\small $63$};
\node[fill=white,inner sep=1.4pt] at (4,12) {\small $63$};
\node[fill=white,inner sep=1.4pt] at (12,12) {\small $60$};
\draw[black!75,line width=.65pt] (8,0) -- (8,16) (0,8) -- (16,8);
\draw[sea,line width=.72pt] (-1,-1) -- (0,-1) -- (0,0) -- (1,0) -- (1,1) -- (-1,1) -- cycle;
\draw[rust,line width=.72pt] (7,12) -- (8,12) -- (8,11) -- (9,11) -- (9,13) -- (7,13) -- cycle;
\draw[rust,line width=.72pt] (11,8) -- (12,8) -- (12,7) -- (13,7) -- (13,9) -- (11,9) -- cycle;
\end{scope}
\begin{scope}[shift={(44,0)}]
\fill[sea!38] (-1,-1) -- (0,-1) -- (0,0) -- (1,0) -- (1,1) -- (-1,1) -- cycle;
\fill[rust!48] (7,12) -- (8,12) -- (8,11) -- (9,11) -- (9,13) -- (7,13) -- cycle;
\fill[rust!48] (11,8) -- (12,8) -- (12,7) -- (13,7) -- (13,9) -- (11,9) -- cycle;
\foreach \j in {1,...,15}{
\draw[black!22,line width=.16pt] (0,\j) -- (16,\j) (\j,0) -- (\j,16);
}
\draw[black!22,line width=.16pt] (-1,0) -- (0,0) (0,0) -- (0,1);
\draw[line width=.55pt] (-1,-1) -- (0,-1) -- (0,0) -- (16,0) -- (16,16)
  -- (0,16) -- (0,1) -- (-1,1) -- cycle;
\draw[black!78,line width=.44pt] (0,1) -- (1,1) -- (1,0) -- (2,0) -- (2,2) -- (0,2) -- cycle;
\draw[black!78,line width=.44pt] (2,0) -- (4,0) -- (4,1) -- (3,1) -- (3,2) -- (2,2) -- cycle;
\draw[black!78,line width=.44pt] (3,1) -- (4,1) -- (4,0) -- (5,0) -- (5,2) -- (3,2) -- cycle;
\draw[black!78,line width=.44pt] (5,0) -- (7,0) -- (7,1) -- (6,1) -- (6,2) -- (5,2) -- cycle;
\draw[black!78,line width=.44pt] (6,1) -- (7,1) -- (7,0) -- (8,0) -- (8,2) -- (6,2) -- cycle;
\draw[black!78,line width=.44pt] (0,2) -- (2,2) -- (2,3) -- (1,3) -- (1,4) -- (0,4) -- cycle;
\draw[black!78,line width=.44pt] (1,3) -- (2,3) -- (2,2) -- (3,2) -- (3,4) -- (1,4) -- cycle;
\draw[black!78,line width=.44pt] (3,2) -- (5,2) -- (5,3) -- (4,3) -- (4,4) -- (3,4) -- cycle;
\draw[black!78,line width=.44pt] (4,3) -- (5,3) -- (5,2) -- (6,2) -- (6,4) -- (4,4) -- cycle;
\draw[black!78,line width=.44pt] (6,2) -- (8,2) -- (8,3) -- (7,3) -- (7,4) -- (6,4) -- cycle;
\draw[black!78,line width=.44pt] (6,4) -- (7,4) -- (7,3) -- (8,3) -- (8,5) -- (6,5) -- cycle;
\draw[black!78,line width=.44pt] (0,4) -- (2,4) -- (2,5) -- (1,5) -- (1,6) -- (0,6) -- cycle;
\draw[black!78,line width=.44pt] (1,5) -- (2,5) -- (2,4) -- (3,4) -- (3,6) -- (1,6) -- cycle;
\draw[black!78,line width=.44pt] (3,4) -- (5,4) -- (5,5) -- (4,5) -- (4,6) -- (3,6) -- cycle;
\draw[black!78,line width=.44pt] (4,5) -- (5,5) -- (5,4) -- (6,4) -- (6,6) -- (4,6) -- cycle;
\draw[black!78,line width=.44pt] (6,5) -- (8,5) -- (8,6) -- (7,6) -- (7,7) -- (6,7) -- cycle;
\draw[black!78,line width=.44pt] (0,6) -- (2,6) -- (2,7) -- (1,7) -- (1,8) -- (0,8) -- cycle;
\draw[black!78,line width=.44pt] (1,7) -- (2,7) -- (2,6) -- (3,6) -- (3,8) -- (1,8) -- cycle;
\draw[black!78,line width=.44pt] (3,6) -- (5,6) -- (5,7) -- (4,7) -- (4,8) -- (3,8) -- cycle;
\draw[black!78,line width=.44pt] (4,7) -- (5,7) -- (5,6) -- (6,6) -- (6,8) -- (4,8) -- cycle;
\draw[black!78,line width=.44pt] (6,7) -- (7,7) -- (7,6) -- (8,6) -- (8,8) -- (6,8) -- cycle;
\draw[black!78,line width=.44pt] (8,0) -- (10,0) -- (10,1) -- (9,1) -- (9,2) -- (8,2) -- cycle;
\draw[black!78,line width=.44pt] (9,1) -- (10,1) -- (10,0) -- (11,0) -- (11,2) -- (9,2) -- cycle;
\draw[black!78,line width=.44pt] (11,0) -- (13,0) -- (13,1) -- (12,1) -- (12,2) -- (11,2) -- cycle;
\draw[black!78,line width=.44pt] (12,1) -- (13,1) -- (13,0) -- (14,0) -- (14,2) -- (12,2) -- cycle;
\draw[black!78,line width=.44pt] (14,0) -- (16,0) -- (16,1) -- (15,1) -- (15,2) -- (14,2) -- cycle;
\draw[black!78,line width=.44pt] (14,2) -- (15,2) -- (15,1) -- (16,1) -- (16,3) -- (14,3) -- cycle;
\draw[black!78,line width=.44pt] (8,2) -- (10,2) -- (10,3) -- (9,3) -- (9,4) -- (8,4) -- cycle;
\draw[black!78,line width=.44pt] (9,3) -- (10,3) -- (10,2) -- (11,2) -- (11,4) -- (9,4) -- cycle;
\draw[black!78,line width=.44pt] (11,2) -- (13,2) -- (13,3) -- (12,3) -- (12,4) -- (11,4) -- cycle;
\draw[black!78,line width=.44pt] (12,3) -- (13,3) -- (13,2) -- (14,2) -- (14,4) -- (12,4) -- cycle;
\draw[black!78,line width=.44pt] (14,3) -- (16,3) -- (16,4) -- (15,4) -- (15,5) -- (14,5) -- cycle;
\draw[black!78,line width=.44pt] (8,4) -- (10,4) -- (10,5) -- (9,5) -- (9,6) -- (8,6) -- cycle;
\draw[black!78,line width=.44pt] (9,5) -- (10,5) -- (10,4) -- (11,4) -- (11,6) -- (9,6) -- cycle;
\draw[black!78,line width=.44pt] (11,4) -- (13,4) -- (13,5) -- (12,5) -- (12,6) -- (11,6) -- cycle;
\draw[black!78,line width=.44pt] (12,5) -- (13,5) -- (13,4) -- (14,4) -- (14,6) -- (12,6) -- cycle;
\draw[black!78,line width=.44pt] (14,5) -- (15,5) -- (15,4) -- (16,4) -- (16,6) -- (14,6) -- cycle;
\draw[black!78,line width=.44pt] (8,6) -- (10,6) -- (10,7) -- (9,7) -- (9,8) -- (8,8) -- cycle;
\draw[black!78,line width=.44pt] (9,7) -- (10,7) -- (10,6) -- (11,6) -- (11,8) -- (9,8) -- cycle;
\draw[black!78,line width=.44pt] (11,6) -- (13,6) -- (13,7) -- (12,7) -- (12,8) -- (11,8) -- cycle;
\draw[black!78,line width=.44pt] (13,6) -- (15,6) -- (15,7) -- (14,7) -- (14,8) -- (13,8) -- cycle;
\draw[black!78,line width=.44pt] (14,7) -- (15,7) -- (15,6) -- (16,6) -- (16,8) -- (14,8) -- cycle;
\draw[black!78,line width=.44pt] (0,8) -- (2,8) -- (2,9) -- (1,9) -- (1,10) -- (0,10) -- cycle;
\draw[black!78,line width=.44pt] (1,9) -- (2,9) -- (2,8) -- (3,8) -- (3,10) -- (1,10) -- cycle;
\draw[black!78,line width=.44pt] (3,8) -- (5,8) -- (5,9) -- (4,9) -- (4,10) -- (3,10) -- cycle;
\draw[black!78,line width=.44pt] (4,9) -- (5,9) -- (5,8) -- (6,8) -- (6,10) -- (4,10) -- cycle;
\draw[black!78,line width=.44pt] (6,8) -- (8,8) -- (8,9) -- (7,9) -- (7,10) -- (6,10) -- cycle;
\draw[black!78,line width=.44pt] (6,10) -- (7,10) -- (7,9) -- (8,9) -- (8,11) -- (6,11) -- cycle;
\draw[black!78,line width=.44pt] (0,10) -- (2,10) -- (2,11) -- (1,11) -- (1,12) -- (0,12) -- cycle;
\draw[black!78,line width=.44pt] (1,11) -- (2,11) -- (2,10) -- (3,10) -- (3,12) -- (1,12) -- cycle;
\draw[black!78,line width=.44pt] (3,10) -- (5,10) -- (5,11) -- (4,11) -- (4,12) -- (3,12) -- cycle;
\draw[black!78,line width=.44pt] (4,11) -- (5,11) -- (5,10) -- (6,10) -- (6,12) -- (4,12) -- cycle;
\draw[black!78,line width=.44pt] (6,11) -- (8,11) -- (8,12) -- (7,12) -- (7,13) -- (6,13) -- cycle;
\draw[black!78,line width=.44pt] (0,12) -- (2,12) -- (2,13) -- (1,13) -- (1,14) -- (0,14) -- cycle;
\draw[black!78,line width=.44pt] (1,13) -- (2,13) -- (2,12) -- (3,12) -- (3,14) -- (1,14) -- cycle;
\draw[black!78,line width=.44pt] (3,12) -- (5,12) -- (5,13) -- (4,13) -- (4,14) -- (3,14) -- cycle;
\draw[black!78,line width=.44pt] (4,13) -- (5,13) -- (5,12) -- (6,12) -- (6,14) -- (4,14) -- cycle;
\draw[black!78,line width=.44pt] (6,13) -- (8,13) -- (8,14) -- (7,14) -- (7,15) -- (6,15) -- cycle;
\draw[black!78,line width=.44pt] (0,14) -- (2,14) -- (2,15) -- (1,15) -- (1,16) -- (0,16) -- cycle;
\draw[black!78,line width=.44pt] (1,15) -- (2,15) -- (2,14) -- (3,14) -- (3,16) -- (1,16) -- cycle;
\draw[black!78,line width=.44pt] (3,14) -- (5,14) -- (5,15) -- (4,15) -- (4,16) -- (3,16) -- cycle;
\draw[black!78,line width=.44pt] (4,15) -- (5,15) -- (5,14) -- (6,14) -- (6,16) -- (4,16) -- cycle;
\draw[black!78,line width=.44pt] (6,15) -- (7,15) -- (7,14) -- (8,14) -- (8,16) -- (6,16) -- cycle;
\draw[black!78,line width=.44pt] (8,8) -- (10,8) -- (10,9) -- (9,9) -- (9,10) -- (8,10) -- cycle;
\draw[black!78,line width=.44pt] (9,9) -- (10,9) -- (10,8) -- (11,8) -- (11,10) -- (9,10) -- cycle;
\draw[black!78,line width=.44pt] (12,9) -- (13,9) -- (13,8) -- (14,8) -- (14,10) -- (12,10) -- cycle;
\draw[black!78,line width=.44pt] (14,8) -- (16,8) -- (16,9) -- (15,9) -- (15,10) -- (14,10) -- cycle;
\draw[black!78,line width=.44pt] (10,10) -- (11,10) -- (11,9) -- (12,9) -- (12,11) -- (10,11) -- cycle;
\draw[black!78,line width=.44pt] (14,10) -- (15,10) -- (15,9) -- (16,9) -- (16,11) -- (14,11) -- cycle;
\draw[black!78,line width=.44pt] (8,10) -- (10,10) -- (10,12) -- (9,12) -- (9,11) -- (8,11) -- cycle;
\draw[black!78,line width=.44pt] (11,11) -- (12,11) -- (12,10) -- (13,10) -- (13,12) -- (11,12) -- cycle;
\draw[black!78,line width=.44pt] (13,10) -- (14,10) -- (14,11) -- (15,11) -- (15,12) -- (13,12) -- cycle;
\draw[black!78,line width=.44pt] (9,12) -- (10,12) -- (10,11) -- (11,11) -- (11,13) -- (9,13) -- cycle;
\draw[black!78,line width=.44pt] (14,12) -- (15,12) -- (15,11) -- (16,11) -- (16,13) -- (14,13) -- cycle;
\draw[black!78,line width=.44pt] (10,13) -- (11,13) -- (11,12) -- (12,12) -- (12,14) -- (10,14) -- cycle;
\draw[black!78,line width=.44pt] (12,12) -- (14,12) -- (14,14) -- (13,14) -- (13,13) -- (12,13) -- cycle;
\draw[black!78,line width=.44pt] (8,13) -- (10,13) -- (10,14) -- (9,14) -- (9,15) -- (8,15) -- cycle;
\draw[black!78,line width=.44pt] (11,14) -- (12,14) -- (12,13) -- (13,13) -- (13,15) -- (11,15) -- cycle;
\draw[black!78,line width=.44pt] (14,13) -- (16,13) -- (16,14) -- (15,14) -- (15,15) -- (14,15) -- cycle;
\draw[black!78,line width=.44pt] (8,15) -- (9,15) -- (9,14) -- (10,14) -- (10,16) -- (8,16) -- cycle;
\draw[black!78,line width=.44pt] (10,14) -- (11,14) -- (11,15) -- (12,15) -- (12,16) -- (10,16) -- cycle;
\draw[black!78,line width=.44pt] (12,15) -- (13,15) -- (13,14) -- (14,14) -- (14,16) -- (12,16) -- cycle;
\draw[black!78,line width=.44pt] (14,15) -- (15,15) -- (15,14) -- (16,14) -- (16,16) -- (14,16) -- cycle;
\draw[sea,line width=.72pt] (-1,-1) -- (0,-1) -- (0,0) -- (1,0) -- (1,1) -- (-1,1) -- cycle;
\draw[rust,line width=.72pt] (7,12) -- (8,12) -- (8,11) -- (9,11) -- (9,13) -- (7,13) -- cycle;
\draw[rust,line width=.72pt] (11,8) -- (12,8) -- (12,7) -- (13,7) -- (13,9) -- (11,9) -- cycle;
\end{scope}
\end{tikzpicture}
\caption{The marked cells and the forced tile, the uncovered areas
after balancing, and a completed tiling.}\label{fig:example}
\end{figure}

\section{Simply connected regions}\label{s:algorithm}

\subsection{Labeling the cells}\label{ss:labels}
We now find a packing as in Proposition~\ref{prop:boundary}.
Let \ts $W$ \ts be the set of all marked cells and all cells of
candidate tiles.  Give each \ts $u\in W$ \ts a label \ts $\ell(u)$,
either a candidate containing \ts $u$ \ts or \ts $\nothing$.
There are at most \ts $13$ \ts choices.  Impose two rules.
\begin{enumerate}[itemsep=2pt,topsep=4pt]
\item If \ts $u$ \ts is marked, then \ts $\ell(u)\ne\nothing$.
\item If \ts $u,v\in W$ \ts are adjacent and \ts $v\in\ell(u)$,
then \ts $\ell(v)=\ell(u)$.
\end{enumerate}
Since each tile is connected, assigning it to one cell forces the
same label on its other two cells.  Thus the nonempty labels give
precisely a packing of candidates covering all marked cells.

It remains to test, for each component \ts $C$ \ts of \ts $F$,
\begin{equation}\label{eq:sum}
\sum_{u\in C\cap W} \. [\ell(u)\ne\nothing]
\ \equiv\ |C|\pmod 3.
\end{equation}
Here the bracket is one if the assertion holds and zero otherwise.
This is exactly~\eqref{eq:cong}, since the sum counts the covered
cells of \ts $C$, even when a tile meets two components.

\smallskip
\subsection{Distance to the boundary}\label{ss:tree}
Assume that \ts $\Ga$ \ts is simply connected and \ts $n\ge 3$,
since smaller regions cannot be tiled.
Form the plane graph \ts $G$ \ts by joining the centers of adjacent
cells of \ts $\Ga$.  Every missing lattice point lies in the outer
face, since it is joined to infinity by a path of missing cells.
Consequently every cell adjacent to a missing cell is incident to
the outer face.  Also every bounded face is a unit square.
Indeed, take an elementary grid square with interior in the face.
A missing corner would lie in that face.  Hence all four corners
are present, as are all four edges.

Add a vertex \ts $z$ \ts in the outer face.  Join it without crossings
to the vertices along the boundary walk of this face, once per
occurrence.  This may create parallel edges.  The resulting
plane graph \ts $G^+$ \ts has only triangular and quadrilateral faces.
Let \ts $T$ \ts be a breadth-first spanning tree rooted at~$z$.
The \defn{depth} \ts of a vertex is its distance from \ts $z$
\ts in \ts $T$, equivalently in \ts $G^+$.

\smallskip
\begin{lemma}\label{lem:depth}
The depth is at most \ts $30$ \ts on \ts $\Ga\sm F$ \ts and
at most \ts $36$ \ts on \ts $W$.
\end{lemma}
\smallskip
\begin{proof}
The depth of a cell is at most its lattice distance to a missing
cell.  Indeed, follow a shortest grid path to the complement and
replace its last step by the edge to \ts $z$.

Every nonfull block contains a missing cell at distance at most
\ts $15+15=30$ \ts from any cell of the block.  Every marked cell is
within distance two of a nonfull block in the maximum norm, and each
cell of \ts $W$ \ts is within one such step of a mark.  This adds
at most \ts $2(2+1)=6$ \ts grid steps.
\end{proof}

\smallskip
\subsection{A tree of bags}\label{ss:bags}
We adapt Eppstein's proof \cite[Lemma~4]{Epp99} of a result
of Baker \cite{Bak94} (see also \cite[\S3]{DMW17}).  For each face \ts $f$ \ts of \ts $G^+$,
let \ts $U_f$ \ts be the union of the paths in \ts $T$ \ts from its
vertices to \ts $z$.  The paths may be arbitrarily long.
Define the \defn{bag} \ts of \ts $f$ \ts by
\[
B_f \ :=\ (W\cap U_f) \ \cup\
 \bigl\{ C \.:\. C \text{ is a component of } F,\ C\cap U_f\ne\nothing\bigr\}.
\]
For each \ts $u\in U_f\cap W\cap F$ \ts we record both \ts $u$ \ts and its component.

Let \ts $D$ \ts have one vertex for each face of \ts $G^+$.
For every edge of \ts $G^+$ \ts outside \ts $T$, join the faces
on its two sides by an edge of \ts $D$.

\smallskip
\begin{lemma}\label{lem:tree}
The graph \ts $D$ \ts is a tree with the following properties.
\begin{enumerate}[itemsep=2pt,topsep=4pt]
\item Each cell of \ts $W$ \ts and each component of \ts $F$ \ts occurs
in a nonempty connected set of bags.
\item Every adjacent pair in \ts $W$ \ts occurs together in some bag.
Every bag containing a cell of \ts $C\cap W$ \ts also contains \ts $C$.
\item Each bag has at most \ts $4\cdot 2\cdot 36=288$ \ts elements.  The tree and all its bags can be
constructed in time \ts $O(n)$.
\end{enumerate}
\end{lemma}
\smallskip
\begin{proof}
For a vertex \ts $v$ \ts of \ts $G^+$, let \ts $S_v$ \ts be
the set of faces \ts $f$ \ts with \ts $v\in U_f$.  These are the
faces incident to \ts $v$ \ts or any of its descendants in \ts $T$.

We show that \ts $S_v$ \ts is connected in \ts $D$ \ts by induction
from the leaves.  Go around \ts $v$ \ts in cyclic order.  Consecutive
faces across an edge outside \ts $T$ \ts are adjacent in \ts $D$.
Across an edge to a child \ts $w$, both faces belong to \ts $S_w$,
which is connected by induction.  Only the parent edge can interrupt
the cyclic order.  Thus the faces incident to \ts $v$ \ts are
connected within \ts $S_v$, and each child's set meets them.

Since \ts $S_z$ \ts consists of all faces, \ts $D$ \ts is connected.
Euler's formula gives
\[
|E(D)| \ =\ |E(G^+)|-|V(G^+)|+1 \ =\ |V(D)|-1,
\]
so \ts $D$ \ts is a tree.  For adjacent cells \ts $u,v$, the sets
\ts $S_u,S_v$ \ts share every face incident to their common edge.
Hence the bags containing \ts $C$ \ts form the connected set
\ts $\bigcup_{u\in C} S_u$.  This proves~(i) and~(ii).

For~(iii), follow each path from \ts $z$ \ts and stop at depth
\ts $36$ \ts if it goes farther.  By Lemma~\ref{lem:depth} we lose
no cell of \ts $W$.  Nor do we lose any component name, since all
cells on the path beyond depth \ts $30$ \ts lie in a single
component of \ts $F$.  Thus each of at most four paths contributes
at most \ts $36$ \ts cells and as many component names.

Store these truncated paths as we visit the vertices of \ts $T$,
copying the list from parent to child in constant time.  Tracing
all faces visits each edge twice, giving \ts $D$ \ts and its bags
in linear time.
\end{proof}

\smallskip
\subsection{Dynamic programming}\label{ss:finish}
Root \ts $D$ \ts at any face.  By Lemma~\ref{lem:tree}(i), each
cell of \ts $W$ \ts and each component of \ts $F$ \ts has a unique
\defn{highest bag}, the bag closest to the root in which it occurs.
We count a cell only at its highest bag and test the congruence
for a component only at its highest bag.

For each bag form a table.  An entry specifies
\begin{enumerate}[itemsep=2pt,topsep=4pt]
\item a label for each cell in the bag,
\item for each component \ts $C$ \ts in the bag, the sum
in~\eqref{eq:sum} modulo three over cells whose highest bag lies
in the subtree rooted here.
\end{enumerate}
An entry is feasible if the labels extend to the subtree with the
indicated sums, satisfying the two rules within each bag and the
congruences for components whose highest bag lies in the subtree.

Work from the leaves to the root.  Combine each labeling satisfying
the two rules in the bag with every choice of one feasible entry
from each child.  Require agreement on common cells.  For each component
in the bag, add the residues from children containing it and the
contributions of cells counted here.  At the highest bag of
\ts $C$, require the result to equal \ts $|C|$ \ts modulo three.

Indeed, a cell shared by two child subtrees occurs in the parent
bag by Lemma~\ref{lem:tree}(i), so the labelings agree wherever
they overlap.  By~(ii), every adjacent pair is tested and each cell
is counted in the presence of its component name.  By~(i), the sum
for each component reaches its highest bag with every contribution
counted once.  Conversely, a feasible labeling restricts to one of
the combinations tried.  This proves the recursion by induction.
By Proposition~\ref{prop:boundary}, the root table is nonempty
exactly when \ts $\Ga$ \ts is tileable.

\smallskip
\noindent\emph{Running time.}
Radix sort the cells by block and by coordinates.  Merge the
coordinate list with its translates by a fixed set of offsets to
find neighbors, marks and candidate tiles.  Graph search gives the
components.  The grid directions give the embedding, and we trace
the outer face from a leftmost cell.  All this takes linear time,
as does the construction in Lemma~\ref{lem:tree}.

Each bag has bounded size and at most four children, since a face has at most four sides.  With
at most \ts $13$ \ts labels per cell and three residues per component,
each of the \ts $O(n)$ \ts tables takes constant time.  Saving one successful choice per entry recovers the packing.
Balancing and filling the squares as in \ts $\S$\ref{ss:proof}
\ts take linear time in total.  This proves Theorem~\ref{thm:main}.
\hfill$\square$

\smallskip
\subsection{An algorithm linear in the perimeter}\label{ss:perimeter}
Let \ts $p$ \ts denote the perimeter of \ts $\Ga$.  Since
\ts $n=O(p^2)$ \ts and \ts $p\le 4n$, the word RAM of
\ts $\S$\ref{ss:two} \ts uses \ts $O(\log p)$-bit words.

\smallskip
\begin{thm}\label{thm:perimeter}
Given the \ts $p$ \ts unit boundary edges of a simply connected
region \ts $\Ga$, one can decide tileability by $L$-trominos in
time \ts $O(p)$.  If a tiling exists, one can construct a
representation of a tiling in \ts $O(p)$ \ts time and space
and find the tile covering any given cell in \ts $O(\log p)$ \ts time.
\end{thm}
\smallskip
\begin{proof}
We may assume \ts $n\ge 3$.  Keep the cells of \ts $\Ga\sm F$
\ts and all \ts $8\times 8$ \ts squares meeting \ts $W$.
Group the remaining squares into maximal horizontal runs.
Each run lies between two kept squares, since every square with
an exposed side meets \ts $W$.  Our graph has one vertex for each
individually kept cell, one for each cell of a kept square, and
one for each run.

\smallskip
\noindent\emph{Finding the runs.}
The proof of Lemma~\ref{lem:depth} places \ts $W$ \ts within
\ts $36$ \ts grid steps of the boundary.  Thus there are \ts $O(p)$
\ts kept cells and hence \ts $O(p)$ \ts runs.  To find them,
sort the vertical boundary edges in each row and pair consecutive
edges.  This gives the intervals of \ts $\Ga$ \ts in that row.
Intersect the interval lists in each group of \ts $16$ \ts rows
and retain whole aligned blocks to obtain \ts $F$.  List all cells
within \ts $36$ \ts steps of a boundary edge.  Membership in \ts $W$ \ts is
a local test.  Merge this list and its translates by the required
fixed offsets with the row intervals of \ts $\Ga$ \ts and \ts $F$.  Splitting
the intervals of squares of \ts $F$ \ts at the kept squares gives
all the runs.  Radix sorting and merging take \ts $O(p)$ \ts time
in total, since the translated coordinates are \ts $O(p)$.

\smallskip
\noindent\emph{Deciding tileability.}
Contract each run to one vertex in \ts $G$, discarding loops and
retaining one edge per pair of adjacent parts.  Equivalently, join
two parts when they share a boundary segment of positive length.
Scan each row and merge consecutive rows to list these contacts
in order along the sides.  This takes \ts $O(p)$ \ts time since
each run occupies just eight rows.  The components of
\ts $F$ \ts remain connected and distinct.  For \ts $|C|$ \ts in~\eqref{eq:sum},
each kept cell of \ts $C$ \ts contributes one and each run of
length \ts $m$ \ts contributes \ts $64m$.

In each face add a vertex and join it to the vertices on its
boundary walk as in \ts $\S$\ref{ss:tree}.  From the outer vertex
\ts $z$ \ts the distance to each cell of \ts $W$ \ts is still at
most \ts $36$, since the paths in Lemma~\ref{lem:depth} can only
shorten under contraction.  Every kept cell is within \ts $14$
\ts steps of \ts $W$, and each run is adjacent to a kept cell.
Thus a breadth-first tree from \ts $z$ \ts has bounded depth.
Form the bags of \ts $\S$\ref{ss:bags}, recording for a run only
the name of its component.  Each component still occurs in a
connected set of bags, and all edges between cells of \ts $W$ \ts
survive.  Since every face is now a triangle, the bags have bounded
size.  The tables of \ts $\S$\ref{ss:finish} \ts give the desired
packing, if one exists, in time \ts $O(p)$.

\smallskip
\noindent\emph{Recovering a tile.}
For the balancing step in \ts $\S$\ref{ss:proof}, take a spanning
tree in each component of the graph of squares with each run
contracted.  We obtain this graph by the same interval scans.
Root the tree at a kept square.  For each tree edge choose
one pair of squares realizing the contact.  Expanding each run
to a path now gives a spanning tree of the squares.

Record both ends of every run and all squares chosen for contacts.
There are \ts $O(p)$ \ts such records.  Between successive records
in a run the squares form a chain.  Each has one child, and no
candidate meets it since it is disjoint from \ts $W$.  If the child sends residue \ts $r$, we reserve
\ts $3-r$ \ts cells for it when \ts $r\ne 0$, and none otherwise.
In either case the square sends \ts $64+r$ \ts modulo three to its
parent.  Thus a chain of length \ts $m$ \ts adds \ts $64m$ \ts modulo three.
We process it in constant time, storing its direction and initial
residue.

Fix the local coordinates by quadrant and choose one filling for
each successful test in Lemma~\ref{lem:square}.  Store the tiling
explicitly outside the chains.  Radix sort the resulting intervals
by row and left endpoint.  Binary search locates a queried cell
in time \ts $O(\log p)$.  Its position in a chain determines the
two reservations by the same formula, hence the crossing tile or
the local filling.  All queries therefore refer to one tiling.
\end{proof}

\smallskip
\subsection{A second proof of Theorem~\ref{thm:main}}\label{ss:second}
Here we replace Proposition~\ref{prop:boundary} by a result of
Hughes \cite[\S3.1, Steps~2--3]{Hug26a}, see also his Remark~3.
Divide the lattice into vertical strips of eight columns.  Call an
edge joining the two middle columns of a strip a \defn{middle edge}.
A tile \defn{uses} \ts the two grid edges joining its three cells.

Suppose \ts $\Ga$ \ts is tileable.  By Hughes's result it has
a tiling avoiding every middle edge in row \ts $r$ \ts for which
all eight cells of the strip belong to \ts $\Ga$ \ts in each of
rows \ts $r-13,\ldots,r+12$.  Indeed, in each strip apply Step~2 of
\cite{Hug26a} to each maximal interval \ts $[a,b]$ \ts of full rows
of length at least \ts $26$.  This removes all crossings by tiles
whose smaller row index is in \ts $[a+12,b-12]$, which contains
both \ts $r-1$ \ts and \ts $r$.  Only tiles in the strip with
smaller row index in \ts $[a,b]$ \ts are replaced.  The replacements
therefore act on disjoint sets of tiles and require no convexity.

Let \ts $\delta(u)$ \ts be the grid distance of \ts $u$ \ts to
\ts $\zz^2\sm\Ga$.  In \ts $G^+$ \ts delete every middle edge
whose endpoints both have \ts $\delta>16$.  Indeed, every cell
of the corresponding \ts $8\times26$ \ts rectangle is within
\ts $3+13=16$ \ts steps of one of these endpoints.  Thus the
rectangle is full and deleting these edges preserves tileability.

Each maximal run of \ts $m$ \ts consecutive deleted edges in one
strip merges \ts $m+1$ \ts unit faces into a single \ts $1\times(m+1)$
\ts face.  Its two vertical sides are intact, since only horizontal
edges were deleted.  Add a vertex in each such face and join it
to every vertex on its boundary.

Every vertex of the new graph is within \ts $21$ \ts steps of
\ts $z$.  Indeed, a cell with \ts $\delta\le 17$ \ts keeps the path
to \ts $z$ \ts in the proof of Lemma~\ref{lem:depth}, since each
grid step decreases \ts $\delta$.  Each short side of a new rectangle
is a retained middle edge, so one endpoint has \ts $\delta\le16$.
Via the new vertex, all endpoints of deleted edges are within
\ts $18$ \ts steps of \ts $z$.  From any cell walk towards the middle
of its strip.  Within three steps we reach an endpoint of a middle
edge or a cell adjacent to a missing cell.  This gives the bound
\ts $18+3=21$.

Take a breadth-first tree from \ts $z$ \ts in the new graph.
Form the bags as in \ts $\S$\ref{ss:bags}, retaining all cells on
the paths.  Each bag has at most \ts $4\cdot21=84$ \ts cells.
Label each cell by a tile containing it and using two surviving
grid edges.  Rule~(ii) of \ts $\S$\ref{ss:labels} \ts on the
surviving grid edges now guarantees a tiling.  Conversely, Hughes's
result gives such a labeling whenever \ts $\Ga$ \ts is tileable.
We find the deletions by inspecting fixed neighborhoods.
Thus the algorithm of \ts $\S$\ref{ss:finish} \ts without residues
takes linear time.
\hfill$\square$

\section{Regions with holes}\label{s:holes}
A \defn{hole} \ts is a finite connected component of \ts $\zz^2\sm\Ga$.
To allow holes we need only modify the tree of bags in the first proof.

\smallskip
\begin{thm}\label{thm:holes}
For a region of area \ts $n$ \ts with \ts $h$ \ts holes, one can
decide tileability by $L$-trominos and construct a tiling when one
exists in time \ts $n\ts 2^{O(\sqrt{h+1})}$.
\end{thm}
\smallskip
\begin{proof}[Proof sketch]
In the proof of \ts $\S$\ref{ss:tree} \ts add one vertex in each
face of \ts $G$ \ts containing missing cells.  These are the outer
face and the bounded faces other than unit squares, by the same
argument as before.  There are \ts $k\le h+1$ \ts new vertices,
since a connected set of missing cells lies in one face.  Take a
breadth-first spanning forest with these roots.  Lemma~\ref{lem:depth}
and the construction of \ts $B_f$ \ts apply with paths to the
respective roots.

Form \ts $D$ \ts from the edges outside the forest.  The induction
in Lemma~\ref{lem:tree} still proves that each \ts $S_v$ \ts is
connected.  Moreover, \ts $D$ \ts contains the dual tree obtained
by extending the forest to a spanning tree.  By Euler's formula,
\[
|E(D)|-|V(D)| \,=\, k-2.
\]
For \ts $k\ge 3$, repeatedly remove leaves and suppress vertices of
degree two, retaining loops and multiple edges.  Both operations
preserve the difference above.  The resulting plane multigraph has
minimum degree at least three, hence at most \ts $2k-4$ \ts vertices
by the degree sum.  For triangulations the same reduction occurs in
the construction of planar Voronoi diagrams \cite{MP22}.

A \defn{tree decomposition} \ts of a graph consists of sets of vertices
called bags, indexed by a tree.  The bags containing each vertex
form a nonempty subtree, and some bag contains both ends of each edge.
By the planar separator theorem \cite{LT79}, the reduced graph has a
tree decomposition with bags of size \ts $O(\sqrt k)$.  Indeed,
recursively separate the underlying simple graph and include each
separator in all bags below it.  The sizes of the subproblems
decrease by a factor of at least \ts $3/2$, so the separator sizes
along a branch sum to \ts $O(\sqrt k)$.

When subdividing an edge, attach a bag containing its ends and
the new vertex to a bag containing both ends.  Record this new
bag for both new edges.  Restoring a leaf needs only a bag of size
two.  This gives a tree decomposition of \ts $D$.
For \ts $k\le 2$, \ts $D$ \ts is a tree or has just one cycle and
admits bags of size at most three directly.

Replace each bag of faces by the union of their sets \ts $B_f$.
A connected set of faces in \ts $D$ \ts meets a connected set of
bags, so Lemma~\ref{lem:tree}(i),(ii) still holds.  Repeating bags
makes the tree binary.  We obtain \ts $O(n)+k^{O(1)}$ \ts bags of
size \ts $O(\sqrt k)$, with linear work outside the reduced graph
apart from copying bags.  The tables of \ts $\S$\ref{ss:finish}
\ts take \ts $2^{O(\sqrt k)}$ \ts time per bag, with
\ts $O(\log n+\sqrt k)$-bit addresses.
\end{proof}

\smallskip
\noindent\textbf{Prescribed defects.}
Suppose we delete \ts $d$ \ts specified cells from a simply connected
region of area \ts $n$.  Each remaining component has at most
\ts $d$ \ts holes.  Indeed, in each hole choose a cell adjacent to the
component.  It belonged to the original region, since otherwise it
could reach infinity through the original complement.  If it had
survived, it would belong to the component.  Applying Theorem~\ref{thm:holes} separately
to the components gives a total time of \ts $n\ts 2^{O(\sqrt{d+1})}$.

For orthogonally convex regions with \ts $d$ \ts prescribed deletions,
Hughes \cite[Prop.~4]{Hug26a} obtained the bound \ts $2^{O(d)}n^{O(1)}$.
In particular, for Aztec rectangles with a fixed number of defects
\cite[\S6, Problem~1]{AGMSV20}, we obtain linear time in the area.
Here the cells are listed explicitly.  The area can be exponential
in the length of a description by binary dimensions.

\textcolor{blue}{
\subsection*{AI disclaimer}
Except for this disclaimer and minor editing aimed to improve readability, 
this paper is fully written by ChatGPT-6.3 Astra Pro in response to 
several well chosen prompts.  
The author made no mathematical contribution to the paper,
made no effort to check the computations, and takes
no credit for obtaining them.
}
\vskip.99cm

{\footnotesize
\raggedbottom

}

\begin{thebibliography}{abcdefghij}

\bibitem[AARA23]{AARA23}
Anders~Aamand, Mikkel~Abrahamsen, Peter~M.~R.~Rasmussen and Thomas~D.~Ahle,
Tiling with squares and packing dominos in polynomial time,
\emph{ACM Trans.\ Algorithms}~\textbf{19} (2023), Paper No.~30, 28~pp.

\bibitem[Aan09]{Aan09}
Mridul~Aanjaneya, Tromino tilings of domino-deficient rectangles,
\emph{Discrete Math.}~\textbf{309} (2009), 937--944.

\bibitem[ACV21]{ACV21}
Javier~T.~Akagi, Eduardo~A.~Canale and Marcos~Villagra,
Tromino tilings with pegs via flow networks,
\emph{Procedia Comput.\ Sci.}~\textbf{195} (2021), 459--467.

\bibitem[A+20]{AGMSV20}
Javier~T.~Akagi, Carlos~F.~Gaona, Fabricio~Mendoza,
Manjil~P.~Saikia and Marcos~Villagra,
Hard and easy instances of $L$-tromino tilings,
\emph{Theoret.\ Comput.\ Sci.}~\textbf{815} (2020), 197--212.

\bibitem[AG04]{AG04}
J.~Marshall~Ash and Solomon~W.~Golomb,
Tiling deficient rectangles with trominoes,
\emph{Math.\ Mag.}~\textbf{77} (2004), 46--55.

\bibitem[Bak94]{Bak94}
Brenda~S.~Baker, Approximation algorithms for NP-complete problems
on planar graphs, \emph{J.~ACM}~\textbf{41} (1994), 153--180.

\bibitem[BNRR95]{BNRR95}
Dani\`ele~Beauquier, Maurice~Nivat, Eric~R\'emila and Mike~Robson,
Tiling figures of the plane with two bars,
\emph{Comput.\ Geom.}~\textbf{5} (1995), 1--25.

\bibitem[CJ86]{CJ86}
I-Ping~Chu and Richard~Johnsonbaugh,
Tiling deficient boards with trominoes,
\emph{Math.\ Mag.}~\textbf{59} (1986), 34--40.

\bibitem[CL90]{CL90}
John~H.~Conway and Jeffrey~C.~Lagarias,
Tiling with polyominoes and combinatorial group theory,
\emph{J.\ Combin.\ Theory, Ser.~A}~\textbf{53} (1990), 183--208.

\bibitem[DMW17]{DMW17}
Vida~Dujmovi\'c, Pat~Morin and David~R.~Wood,
Layered separators in minor-closed graph classes with applications,
\emph{J.\ Combin.\ Theory, Ser.~B}~\textbf{127} (2017), 111--147.

\bibitem[Epp99]{Epp99}
David~Eppstein, Subgraph isomorphism in planar graphs and related problems,
\emph{J.\ Graph Algorithms Appl.}~\textbf{3} (1999), no.~3, 1--27.

\bibitem[Gol54]{Gol54}
Solomon~W.~Golomb, Checker boards and polyominoes,
\emph{Amer.\ Math.\ Monthly}~\textbf{61} (1954), 675--682.

\bibitem[H+17]{HINSU17}
Takashi~Horiyama, Takehiro~Ito, Keita~Nakatsuka, Akira~Suzuki and Ryuhei~Uehara,
Complexity of tiling a polygon with trominoes or bars,
\emph{Discrete Comput.\ Geom.}~\textbf{58} (2017), 686--704.

\bibitem[Hug26a]{Hug26a}
Tyler~B.~Hughes, A polynomial-time decider and tiling constructor for
$L$-tromino tilings of defect-free orthogonally convex regions,
preprint (2026), 7~pp., \ts
\href{https://mathdiscoveries.org/static/papers/l-tromino-orthoconvex-polytime-decider/2026-12-28-v8/l-tromino-orthoconvex-polytime-decider-2026-12-28-v8-paper.pdf}{{\tt Math Discoveries}, v8}.

\bibitem[Hug26b]{Hug26b}
Tyler~B.~Hughes, Which Young diagrams $L$-trominoes tile:\ three
exceptional classes, all with Durfee square at most~$4$,
preprint (2026), 5~pp., \ts
\href{https://mathdiscoveries.org/static/papers/l-tromino-tilings-of-young-diagrams/2026-12-25-v3/l-tromino-tilings-of-young-diagrams-2026-12-25-v3-paper.pdf}{{\tt Math Discoveries}, v3}.

\bibitem[KK92]{KK92}
Claire~Kenyon and Richard~Kenyon, Tiling a polygon with rectangles,
in \emph{Proc.\ 33rd FOCS}, IEEE, 1992, 610--619.

\bibitem[LT79]{LT79}
Richard~J.~Lipton and Robert~Endre~Tarjan, A separator theorem for planar graphs,
\emph{SIAM J.\ Appl.\ Math.}~\textbf{36} (1979), 177--189.

\bibitem[MP22]{MP22}
D\'aniel~Marx and Micha\l~Pilipczuk,
Optimal parameterized algorithms for planar facility location problems
using Voronoi diagrams,
\emph{ACM Trans.\ Algorithms}~\textbf{18} (2022), Paper No.~13, 64~pp.

\bibitem[Mey25]{Mey25}
Thierry~Meyrath, Tiling deficient staircase regions with $L$-trominoes,
\emph{Math.\ Mag.}~\textbf{98} (2025), 412--424.

\bibitem[MR01]{MR01}
Cristopher~Moore and John~Michael~Robson,
Hard tiling problems with simple tiles,
\emph{Discrete Comput.\ Geom.}~\textbf{26} (2001), 573--590.

\bibitem[Pak00]{Pak00}
Igor~Pak, Ribbon tile invariants,
\emph{Trans.\ Amer.\ Math.\ Soc.}~\textbf{352} (2000), 5525--5561.

\bibitem[Pak03]{Pak03}
Igor~Pak, Tile invariants:\ new horizons,
\emph{Theoret.\ Comput.\ Sci.}~\textbf{303} (2003), 303--331.

\bibitem[PST16]{PST16}
Igor~Pak, Adam~Sheffer and Martin~Tassy, Fast domino tileability,
\emph{Discrete Comput.\ Geom.}~\textbf{56} (2016), 377--394.

\bibitem[PY13]{PY13}
Igor~Pak and Jed~Yang, Tiling simply connected regions with rectangles,
\emph{J.\ Combin.\ Theory, Ser.~A}~\textbf{120} (2013), 1804--1816.

\bibitem[Rem05]{Rem05}
Eric~R\'emila, Tiling a polygon with two kinds of rectangles,
\emph{Discrete Comput.\ Geom.}~\textbf{34} (2005), 313--330.

\bibitem[Thu90]{Thu90}
William~P.~Thurston, Conway's tiling groups,
\emph{Amer.\ Math.\ Monthly}~\textbf{97} (1990), 757--773.

\bibitem[YS26]{YS26}
Chao~Yang and Jian~Shen,
NP-completeness of tiling simply connected regions with three rectangles,
preprint (2026), 17~pp., \ts \href{https://arxiv.org/abs/2612.31055}{{\tt arXiv:2612.31055}}.

\bibitem[YZ24]{YZ24}
Chao~Yang and Zhujun~Zhang,
NP-completeness of tiling finite simply connected regions with a fixed
set of Wang tiles, preprint (2024), 16~pp., \ts
\href{https://arxiv.org/abs/2405.01017}{{\tt arXiv:2405.01017}}.

\bibitem[Yan13]{Yan13}
Jed~Yang, \emph{Computational complexity and decidability of tileability}
Ph.D. thesis, UCLA, Los Angeles, CA, 2013, 122~pp.
\end{thebibliography}
\end{document}